%% file: main.tex
\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,hmargin=1.05in,vmargin=1in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[round,authoryear]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{163854}
\definecolor{sea}{HTML}{006859}
\hypersetup{pdftitle={Multiclass separation at every real margin},
pdfauthor={Joshua Nunley},colorlinks=true,citecolor=sea,linkcolor=ink,urlcolor=sea}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}

\newcommand{\Law}{\operatorname{Law}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\st}{\mathsf{St}}

\allowdisplaybreaks[1]
\begin{document}
\title{Multiclass separation at every real margin}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
Fix the number of classes. How large a margin can orthonormal score directions fit to independent labels on a Gaussian sample? We give exact thresholds at every real margin for unrestricted fitting, for stability under small Gaussian perturbations and for access through $o(nd)$ adaptive scalar linear measurements of the $n$ by $d$ data matrix. The two restrictions give the same curve. Above threshold one procedure meets both restrictions and fits every row using $O(\log n)$ matrix products. At nonnegative margins all three thresholds in $d/n$ equal a mean squared distance per score direction. At negative margins both curves exceed this prediction, by order $|t|^3$ as the margin $t$ approaches zero. At $t=-\sqrt2\,a$ with $a$ large, unrestricted fitting accommodates a factor of order $\log a$ more observations per dimension. We also identify the $\log\log a$ term in the unrestricted capacity. Both main theorems are proved in Lean.
\end{abstract}

\input{question}
\input{prices}
\input{fit}
\input{repair}
\input{faces}
\input{tail}
\input{scope}
\input{references}
\end{document}

%% file: question.tex
\section{Fitting random labels}

Consider three classes with independent uniform labels. At dimension just above
$5n/12$, a plane can be chosen so that one sector of angle $120^\circ$ contains
every observation of class one, the next sector every observation of class two
and the last sector every observation of class three. A procedure seeing only
a vanishing fraction of the matrix through adaptive linear measurements can
do this too. Below that ratio even unrestricted fitting fails. What happens if
each class is allowed to lose by a small amount? And how much can access to
the full sample eventually help?

Let $X$ be an $n$ by $d$ matrix of independent standard normals, with
$d/n\to\delta\in(0,\infty)$. The labels $\ell_i$ are independent uniform
draws from $[k]=\{1,\ldots,k\}$, independent of $X$, with $k\ge2$ fixed. Use
orthonormal coordinates in $E=\mathbf1^\perp\subset\R^k$ and put $r=k-1$.
Choose $Q\in\st(d,r)$, meaning $Q^\top Q=I_r$. Regard the rows $y_i$ of
$XQ$ as points of $E$. Thus the $k$ score vectors in feature space form
a fixed regular simplex up to rotation. There is no intercept. Write
\[
 v_\ell=e_\ell-\mathbf1/k,\qquad
 K_\ell(t)=\{y\in E:y_\ell-y_j\ge t\text{ for all }j\ne\ell\}
           =tv_\ell+K_\ell(0).
\]
Fitting margin $t$ means $y_i\in K_{\ell_i}(t)$ for every $i$. For $t<0$
the correct class may trail the winning score by at most $|t|$. The frame
normalization is essential here. A norm ball would admit the zero classifier.

\lead{Access to the sample.}
All procedures are measurable, receive the labels for free and may use an
independent seed $\omega$. We compare unrestricted choice of the frame
with two separate restrictions.
\begin{enumerate}
\item A sequence of procedures is stable if, for $X'$ an independent copy,
\begin{equation}\label{eq:stable}
 \lim_{\rho\uparrow1}\limsup_n
 \E\|Q(X,\ell,\omega)-Q(\rho X+\sqrt{1-\rho^2}X',\ell,\omega)\|_F^2=0 .
\end{equation}
The ordered frame itself must be stable. Labels and seed are shared.
\item A measurement procedure asks at most $o(nd)$ questions with a deterministic
bound. Each answer is the exact scalar $\tr(A^\top X)$, with $A$ chosen
from the labels, seed and previous answers. Processing is otherwise unrestricted.
\end{enumerate}
A product by $X$ or $X^\top$ of width $r$ counts as $nr$ or $dr$ answers.
These are access and stability statements. They do not characterize all
polynomial-time procedures.

For a fresh standard Gaussian $Z$ on $E$ and independent uniform $\ell$ put
\[
 c(t)=\frac1r\E\dist^2(Z,K_\ell(t)),\qquad
 L_t(Q)^2=\frac1n\sum_i\dist^2(y_i,K_{\ell_i}(t)).
\]
We give the formulas for $\delta_{\rm all}$ and $\delta_{\rm res}$ in
Section~\ref{sec:prices}.

\begin{theorem}[All margins]\label{th:main}
For each fixed real $t$, the critical ratio is $\delta_{\rm all}(t)$ for
unrestricted fitting and $\delta_{\rm res}(t)$ under either restriction.
Below the corresponding critical ratio there is an $\epsilon>0$ such that
$\PP\{L_t(Q)\le\epsilon\}\to0$ for every sequence of procedures in the class.
Above it, a sequence in the class fits margin $t$ on every row with probability
tending to one. Above $\delta_{\rm res}(t)$ a single such sequence meets both
restrictions using $O(\log n)$ products of width at most $r$.
Below $\delta_{\rm res}(t)$ the loss stays above $\epsilon$ even for
procedures that ask $\kappa nd$ questions, for some $\kappa>0$ depending on
$t,\delta,k$ (Proposition~\ref{prop:fraction}).

Both curves are continuous and strictly increasing from zero to infinity.
For $t\ge0$ both equal $c(t)$. For $t<0$,
\[
 c(t)<\delta_{\rm all}(t)\le\delta_{\rm res}(t),\qquad
 \delta_{\rm all}(t)-c(t),\ \delta_{\rm res}(t)-c(t)
                 \ \text{are both }\Theta_k(|t|^3)\quad(t\uparrow0).
\]
\end{theorem}

The inverse curves give the suprema of fixed achievable margins at each
ratio. The procedure can depend on the desired fixed slack and is chosen
before observing the sample. We make no assertion at equality. At small
negative margins the cubic discrepancy measures the error of continuing
the distance formula. It does not determine the difference between the curves.

\begin{theorem}[Permissive margins]\label{th:rare}
Write $\alpha_i=1/\delta_i$ for capacity in observations per dimension,
$p=\PP\{\N(0,1)>a\}$ and $t=-\sqrt2\,a$. In the limit $a\to\infty$ after
the proportional limit,
\[
 p\alpha_{\rm all}(t)=\log a+\log\log a+O_k(1),
 \qquad p\alpha_{\rm res}(t)=\Theta_k(1).
\]
\end{theorem}
In particular the two restrictions have a common strict cost for all
sufficiently negative margins. The upper bound on $\delta_{\rm res}$ is
$\delta_{\rm res}(t)\le p$ for all $a\ge0$ and every number of classes.

\lead{Context.}
The pairwise score inequalities are those of joint multiclass classification
\citep{crammer}. General coefficient matrices, signal-dependent labels and
the existence of a multinomial likelihood maximizer require different
tests. See \citet{asgari} on multinomial regression and \citet{loureiro}
on convex learning of Gaussian mixtures. No inference about partial
separation in those models is intended here.

For two classes a label-dependent sign change turns the problem into the
spherical perceptron at scalar margin $t/\sqrt2$. In particular
$c(t)=\E(t/\sqrt2-G)_+^2$ for $G\sim\N(0,1)$. For negative scalar margins
\citet{aronow} already give the unrestricted capacity and the cubic
discrepancy near the transition. See also \citet{fu} on perceptron free
energies, \citet{alaoui} on algorithmic pure states and \citet{mzz}
on the large negative regime. We borrow the centered second moment idea
of the last paper. The joint inequalities here require control of an entire
matrix of overlaps.

The scalar algorithmic projection theory of \citet{hss} and the
measurement simulation of \citet{zhangsun} are closely related.
Our two projection inputs are the marked, unrestricted law of
\citet{full} and the restricted constructions and converses of
\citet{access}. The latter treat unlabelled projections. We give the
finite-label extension needed here. The correction of exceptional rows
comes from \citet{empty} and is proved below for this application.
The new steps concern the common margin constraint, its last interval of
Gaussian variance near zero margin and the capacity comparison for rare
violations.

%% file: prices.tex
\section{The two threshold formulas}\label{sec:prices}

A schedule $S$ is a continuous increasing path of symmetric matrices from
zero to $I_r$, indexed by $[0,1]$. Increasing always means nondecreasing
in positive semidefinite order. Observe a continuous centered Gaussian
process $B$ starting at zero, with independent increments of covariance
$\dd S$. Its filtration $\cF_s$ includes an independent uniform label $\ell$
and independent atomless seed at time zero. Write $P_s$ for conditional
expectation given $\cF_s$, and $M(D)=\E DD^\top$.

A price $K$ is a continuous increasing positive definite matrix path.
For square integrable terminal displacements $D$ define
\begin{align}
 V(S,K)&=\int_0^1 K_s:\dd S_s
        =K_0:I+\int_0^1(I-S_s):\dd K_s,\label{eq:budget}\\
 C_{S,K}(D)&=K_0:M(D)+\int_0^1 M(D-P_sD):\dd K_s,\label{eq:cost}\\
 J_t(S,K)&=\frac1{V(S,K)}
 \inf\{C_{S,K}(Y-B_1):Y\in K_\ell(t)\ \text{a.s.}\}.\label{eq:test}
\end{align}
All integrals use the trace pairing and entrywise Stieltjes integration.
The infimum uses square integrable $\cF_1$-measurable choices.
The letter $K$ without a class subscript denotes a price throughout.
The cost charges each orthogonal increment of the predictor of $D$
at the price when it becomes known, including the initial prediction
at price $K_0$. This follows by summing by parts for step approximations,
whose error is bounded by the uniform price error times $\E\|D\|^2$.
In particular $\sqrt C$ is a norm.

A \emph{compatible pair} has $S$ piecewise linear and
\[
       K_s^{-1}=A+\int_s^1\lambda(q)\,\dd S_q
\]
for $A\succ0$ and a nonnegative nondecreasing scalar step function
$\lambda$. The two thresholds are
\begin{equation}\label{eq:main}
 \boxed{\quad\delta_{\rm all}(t)=\sup_{(S,K)\ {\rm compatible}}J_t(S,K),
 \qquad
 \delta_{\rm res}(t)=\inf_S\sup_K J_t(S,K).\quad}
\end{equation}
In the second formula the schedule must work for all prices. The terminal
choice in either formula can depend on the test. Neither expression assumes
commuting covariance increments.

\subsection{Why there is room to strengthen the margin}\label{sec:inverse}

Each $\sqrt{J_t}$ is nondecreasing, convex by the triangle inequality
and convex combinations of feasible choices, and 1-Lipschitz. Indeed,
increasing $t$ by $b>0$ costs at most $b$ in normalized norm by adding
$bv_\ell$ at time zero, since $K_0:M(v_\ell)\le\tr K_0\le V$.
The constant identity price gives $c(t)$ for every schedule. It is
compatible, and $c(t)>0$ for every finite $t$, tending to infinity as
$t\to\infty$ by considering just one competitor.

For $t<0$ use $Y=B_\tau$ with $\tau$ the first hit of radius
$|t|/\sqrt2$, or time one if no earlier hit occurs. Every such endpoint is feasible.
The predictor of $Y-B_1$ is the negative of the increments after the stop.
The martingale isometry and the increment form of \eqref{eq:cost} bound
its cost by
\[
          \int_0^1\PP\{\tau<s\} K_s:\dd S_s
                        \le (2r/t^2) V(S,K)
\]
by the maximal inequality for $\|B_s\|^2$. Thus both square roots in
\eqref{eq:main} are finite and 1-Lipschitz, with limit zero at $-\infty$.
For $t_1<t_2$ choose $t_0<t_1$ negative with $\sqrt{2r}/|t_0|<\sqrt{c(t_1)}$.
Write $t_1=(1-b)t_0+bt_2$. The bound
$\sqrt{J_{t_1}}\le(1-b)\sqrt{2r}/|t_0|+b\sqrt{J_{t_2}}$
passes through either order of extrema and gives strict increase, even
for the infimum over schedules. Consequently above either threshold
we may first fit at a slightly stronger fixed margin $t'>t$.

\subsection{Full access}\label{sec:full}

Give the label set the discrete metric and use the product Euclidean metric
for labels and scores (embed the labels as $e_\ell/\sqrt2$).
Quadratic Wasserstein distance $W_2$ is the least root mean square distance
in a coupling. Put $H(\ell,z)=-\min(1,\dist(z,K_\ell(t)))$.
By \citet[Section~3, equation (22)]{full}, with $u=\sqrt\delta$ and
the displacement rescaled here by $u$, the limiting maximum empirical
average of this bounded Lipschitz reward is
\begin{equation}\label{eq:cool}
 \inf_{(S,K)\ {\rm compatible}}\ 
 \sup_D\left\{\E H(\ell,B_1+D)+\frac{\delta V(S,K)-C_{S,K}(D)}{2}\right\}.
\end{equation}
The limit is nonpositive and equals zero if every test in \eqref{eq:main}
passes, by using almost minimizers in \eqref{eq:test}.
Conversely, suppose the limit is zero. Fix one compatible pair and
multiply the price by $\epsilon>0$, preserving compatibility. The inner
supremum is nonnegative, so some $D_\epsilon$ satisfies
\[
  C_{S,K}(D_\epsilon)+2\epsilon^{-1}\E[-H(\ell,B_1+D_\epsilon)]
                           \le\delta V(S,K)+\epsilon.
\]
Thus the displacement second moments are bounded since $K_0\succ0$.
A subsequential weak limit of the joint output laws as $\epsilon\downarrow0$
is supported on the constraints. By the lower semicontinuity in
\citet[Section~3.1, equation (20)]{full}, the infimal cost for this law
at the fixed pair is at most $\delta V$. Hence $J_t(S,K)\le\delta$.

If the limit is strictly negative, the bound $-\sum_i H(\ell_i,y_i)/n
\le L_t(Q)$ proves the converse. At zero we need a \emph{single} supported
law that can be fitted in $W_2$. Almost surely the empirical laws at
near maxima are tight with bounded second moments, by the Gaussian
operator norm bound. Take a weak limit on a realization satisfying
\citet[Theorem~7]{full}. The limit is supported on the constraints, and
belongs to the deterministic feasible region of that theorem. Fix any
such law. The theorem now gives approachability of this fixed law along
the full sequence almost surely. Condition on typical label arrays under
independent sampling across sizes, then apply \citet[Lemma~8]{full}
and integrate back. The minimum $W_2$ error tends to zero in probability.
For measurable approximate choices one may search a countable dense
set of frames. Section~\ref{sec:repair} turns the approximation at $t'$
into a fit on every row at $t$.

%% file: fit.tex
\section{Keeping a label in the restricted projection experiment}\label{sec:fit}

Write $u=\sqrt\delta$. Choose a finite schedule
$0=S_0\preceq\cdots\preceq S_m=I$. Draw independent centered Gaussian
increments $g_j$ with covariances $S_j-S_{j-1}$, independently of the
uniform label and seed. Let $\mathcal G_j$ include these two initial
variables and the first $j$ increments. Define $\cL$ as the $W_2$ closure
of the joint laws
\begin{equation}\label{eq:delay}
 \Law\Big(\ell,\sum_{j=1}^m g_j+uD\Big),\qquad
 M(D)\preceq I,\quad
 M(D-\E[D\mid\mathcal G_{j-1}])\preceq I-S_j\quad(1\le j\le m)
\end{equation}
over all finite schedules and square integrable $\mathcal G_m$-measurable
$D$. The units of $D$ in this section are those of \citet{access}.
One predicts before seeing the increment but pays against the remaining
covariance after it.

\begin{lemma}[Finite labels]\label{lem:labels}
Under either restriction the distance of the fitted joint empirical law
to $\cL$ in bounded Lipschitz metric tends to zero in probability.
Conversely for every $\nu\in\cL$ and fixed $\epsilon>0$, a procedure
meeting both restrictions achieves $W_2$ error below $\epsilon$ with
probability tending to one, using a bounded number of products.
\end{lemma}

\begin{proof}
We spell out the changes needed to the proof of
\citet[Theorem~1, Sections~2--7]{access}. Merely ignoring the labels in
the output law would lose the constraint. We need only weak confinement
in the first direction. This avoids recovering moments carried by
vanishing sets of rows.

For \eqref{eq:delay} two conventions from Section~2 of that paper will be
useful. Predictors may use auxiliary records as long as each next
increment is independent of the past records and increments. Keep the
label and simulate the other records in chronological order from their
conditional laws using fresh uniforms available initially. This gives the
same joint law, and actual conditional means can only improve the bounds.
Also, slack $\eta I$ in each matrix inequality can be removed by dividing
the covariance path by $1+\eta$, scaling each increment and $D$ by
$(1+\eta)^{-1/2}$ and appending independent covariance
$\eta I/(1+\eta)$. The final predictor already knows the displacement.
At $0<\eta\le1$ the change in the fitted law is $O_{r,u}(\sqrt\eta)$
in $W_2$, coupling identical labels.

\lead{Construction.}
Use Section~3 of \citet{access} with the seed enlarged by the row's label.
This is a valid initial probability space for the predictable orthogonal
decomposition there. In particular the completed displacement has Gram
$I$, and its projection onto the information before step $j$, including
the completion space, has Gram at least $S_j$ by \eqref{eq:delay}.
Thus the orthogonal blocks can be chosen exactly as there. Approximate
their function components by bounded Lipschitz functions of the Gaussian
history and a uniform seed separately for each label, orthogonalizing
over the joint law. Use the actual labels and independent row seeds.
The fresh Gaussian arrays in the alternating products remain independent
of this initial information. The joint law of large numbers now applies
to the label and ideal row outputs, and the mean square errors in the
construction couple the computed outputs at identical labels. All the
stability estimates are conditional on the same initial variables on
both sides, with a common Lipschitz bound over finitely many labels.
Approximation and the definition of the closure give the asserted
fixed-accuracy procedure.

\lead{Measurements.}
Suppose a fixed positive bounded Lipschitz discrepancy has nonvanishing
probability along a subsequence. Condition on deterministic labels of
asymptotically uniform frequencies with this property, and fix the
seed if needed. Apply \citet[Theorem~10]{zhangsun} as in Section~4.3
of \citet{access}. At any sufficiently small fixed $b>0$, $o(nd)$ scalar
questions can be simulated in law by $o(d)$ products on a coupled standard
Gaussian matrix, with the common output and with operator error at most
$C b^{1/8}\sqrt d$ with probability tending to one. Rowwise coupling
changes the joint empirical law by at most $C b^{1/8}\sqrt{rd/n}$ in
$W_2$. Choose $b$ small enough to keep a positive discrepancy.

Recall the product transcript of \citet[Sections~4.1--4.2]{access}.
After padding the requests, the output is a sum of fresh Gaussian blocks
with final coefficient matrices, plus $u$ times row corrections and an
$o_p(\sqrt n)$ Frobenius error. The final coefficients stack to an
isometry. Group the blocks in chronological order with covariance traces
at most $\eta$ except for large singletons. Write $A_j$ for the sum of
coefficient Grams of group $j$, $g_j$ for its Gaussian part on a sampled
row and $h_j$ for its row correction. The empirical Grams of the $h_j$
are bounded by $A_j$ with zero cross Grams. At fixed group count the
uniform freshness proof there applies with the deterministic row
label in every past test. Indeed multiply a past test by each class
indicator. The centered row differences for fixed coefficients and cuts
remain conditionally independent and bounded. The net sizes, extension
estimates and timing of each singleton's predictable correction are
unchanged.

Consequently we may take deterministic violating transcripts satisfying
the vanishing errors and freshness tests, and extract a weak limit of
the marked row records, with convergent $A_j$ and fixed group pattern.
The number of groups is bounded at fixed $\eta$. In the limit each $g_j$
has law $\N(0,A_j)$ independently of the label and past pairs, also
independently of $h_j$ jointly with this past for a singleton. Use
$S_j=\sum_{i\le j}A_i$ and $D=\sum_j h_j$. Predict by the preceding
partial sum, including the current $h_j$ for a large singleton.
Lower semicontinuity of the squared errors gives $M(D)\preceq I$ and
residual bound $I-S_j+\eta I$ by the empirical Gram inequalities.
Removing the slack contradicts the discrepancy for sufficiently small $\eta$.

\lead{Stability.}
Use the branching argument of \citet[Sections~5--7]{access}. For clarity,
the stability hypothesis is averaged over labels. Include typical
frequencies in a violation of probability bounded below by $q>0$.
Truncate the Hermite expansion of the frame in $X$ only. By
\eqref{eq:stable}, for any $a>0$ a fixed truncation degree gives squared
error below $qa^2/8$ in expectation for large $n$, since degree $j$
is charged $2(1-\rho^j)$ times its energy. Now fix both labels and seed
in each dimension with conditional probability at least $q/2$ of violation
and truncation error at most $a$ in norm. The conditional squared norm
of the truncation in $L^2$ is at most $r$. These are precisely the inputs
to the rest of the one-record argument in Section~5. Add the joint
empirical law in weak topology to the record along with the score second
moment. This gives a compact record space under the same moment bound,
so the finite partitions and common record selection apply.

In the comparison of Sections~6--7 the leaf constraint on the score array
now uses that joint law with the fixed labels. It remains closed, with
the same compact norm restriction. The Gram replacement, lifting and node
bounds do not use any row symmetry of this constraint. To specify the
resulting bounds, let $R_0\preceq\cdots\preceq R_m=I$ be the overlap path
there, with $\tr(R_j-R_{j-1})\le\eta$ for $j\ge1$, taking $a$ sufficiently
small. Sample a uniform row and leaf, retaining the row's label. The
Gaussian path has covariance schedule $S_j=(j/m)R_j$. In the successive
limits of dimension and branching factor the joint output has the common
violating law and equals $(\ell,\sum_j g_j+uD)$. The node bound gives
$M(D)\preceq I$ and predictors before draw $j$ of error at most $I-R_{j-1}$.
Only lower semicontinuity is needed. For independence, the average of a
bounded test of the next Gaussian increment over $b$ children has expected
absolute discrepancy at most its sup norm divided by $\sqrt b$ for each
row. A test of the past, including the label and predictors, is constant
over these children, so multiplication and averaging still prove freshness
even though the predictors may use the whole tree. Since
$S_j\preceq R_j\preceq R_{j-1}+\eta I$, the same slack removal contradicts
the fixed discrepancy. This proves the lemma.
\end{proof}

\subsection{A law supported on the target sets}\label{sec:law}

The weak closure of $\cL$ consists of laws with bounded second moment,
uniformly by \eqref{eq:delay}, and is compact. For a law in this closure
there is a continuous schedule $S$ such that for every price $K$,
\begin{equation}\label{eq:law}
    \inf_{\Law(\ell,B_1+uD)=\nu} C_{S,K}(D)\le V(S,K).
\end{equation}
Indeed embed each finite path by linear interpolation with $\tr S_s=rs$.
Between two dates use the previous date's predictor, so the residual
matrix is at most $I-S_s$ by the delay. Hence the price bounds hold by
\eqref{eq:budget}. The schedules are $r$-Lipschitz in operator norm.
Take a uniformly convergent subsequence and use
\citet[Section~3.1]{full} for lower semicontinuity with varying schedules.
Here the budget converges by \eqref{eq:budget}. The argument applies to
every fixed price on this same subsequence.

If $\delta<\delta_{\rm res}(t)$ no such law is supported on the constraints,
by substituting $uD$ in \eqref{eq:test}. Thus the continuous functional
$\nu\mapsto\int(-H)\,\dd\nu$ has strictly positive minimum on the weak
closure. Lemma~\ref{lem:labels} gives the desired converse.
For measurements more is true.

\begin{proposition}[A positive fraction of the measurements]\label{prop:fraction}
Fix $t$ and $0<\delta<\delta_{\rm res}(t)$. There are $\epsilon,\kappa>0$
such that for all sufficiently large $n$ and $|d/n-\delta|\le\kappa$ every
procedure that asks at most $\kappa nd$ scalar questions satisfies
\[
 \PP\{L_t(Q)\le\epsilon\}\le 2e^{-\kappa d}
   +\PP\Big\{\max_{j\le k}\Big|\frac{\#\{i:\ell_i=j\}}n-\frac1k\Big|>\kappa\Big\}.
\]
The same holds for procedures that use products with at most $\kappa d$
columns in total. By Hoeffding's inequality the last term is at most
$2ke^{-2\kappa^2n}$.
\end{proposition}
\begin{proof}
First consider products. Condition on the seed and the labels. In the
notation of the proof of Lemma~\ref{lem:labels}, fix the trace bound
$\eta$ and a tolerance $\tau>0$ for the transcript errors and for the
finitely many freshness tests. The net and concentration bounds of
\citet[Sections~4.1--4.2]{access} show that all of them hold up to $\tau$
outside an event of probability $e^{-\kappa d}$, if there are at most
$\kappa d$ columns and $\kappa$ is small in terms of $\eta$ and $\tau$.
The rest of that proof is deterministic. Suppose that on such good events
there were labels with class frequencies tending to $1/k$ and transcripts
with $\tau\to0$ and $L_t(Q)\to0$. A weak limit of the marked row records
would be supported on the constraints and within $O_{r,\delta}(\sqrt\eta)$
of $\cL$ in $W_2$. For small $\eta$ this contradicts the positive minimum
of $\nu\mapsto\int(-H)\,\dd\nu$ on the weak closure of $\cL$. So one
choice of $\epsilon,\tau,\kappa$ works for all large $n$.

For scalar questions apply \citet[Theorem~10]{zhangsun} at a small fixed
$b>0$. After decreasing $\kappa$, at most $\kappa nd$ questions become
products with few enough columns for the first part. The two matrices
differ by at most $Cb^{1/8}\sqrt d$ in operator norm outside an event of
exponentially small probability. This changes $L_t$ by at most
$Cb^{1/8}\sqrt{rd/n}$, which is below $\epsilon/2$ for small $b$. Decrease
$\epsilon$ and $\kappa$ once more.
\end{proof}

For sufficiency take $S$ with $\sup_K J_{t'}(S,K)<\delta$ at a stronger
margin. We give the support version of the separation argument of
\citet[Section~8]{access}. Fix a grid of interior dates $s_i$. Form tuples
of the matrices
\[
   M(D),\qquad M(D-P_{s_i}D)\quad\text{for }B_1+uD\in K_\ell(t')
                      \ \text{a.s.}
\]
Add the product positive semidefinite cone. The resulting set is convex
by mixing on an observed initial coin. Its closure contains
$(I,(I-S_{s_i})_i)$. Otherwise strict separation gives positive
semidefinite weights $A_0,A_i$ whose weighted error infimum exceeds
the weighted bounds. Start a price at $A_0+\epsilon I$ and increase it
by $A_i$ linearly on a short interval immediately before $s_i$.
The residual matrices decrease in time, so \eqref{eq:cost} dominates
the weighted error for every $D$. The budget approaches the weighted
bounds as $\epsilon$ and interval lengths tend to zero. This contradicts
the choice of schedule after scaling by $u$.

Take increasingly fine grids with vanishing additive slack. The joint
laws of $(\ell,B_1+uD)$ have bounded second moments. Take a subsequential
weak limit $\nu$, still supported on the closed constraints. To see
that $\nu\in\cL$, fix a coarser grid contained in every sufficiently fine
one, using nested grids. Keep the label, its Gaussian grid increments,
the predictors at the interior grid points and the displacement.
Extract a further joint weak limit by the moment bounds. Freshness of
increments follows by bounded continuous product tests. The limiting
output has law $\nu$ and the recorded predictors meet the grid bounds by
lower semicontinuity. Simulate these records as in Lemma~\ref{lem:labels}.
Using zero at the first step and the preceding grid predictors thereafter
gives \eqref{eq:delay} up to the maximal covariance increment in operator
norm. Refine the coarser grid and remove this slack. The change in $W_2$
tends to zero from the \emph{fixed} law $\nu$, without requiring convergence
of prelimit second moments. The construction of Lemma~\ref{lem:labels}
now applies.

%% file: repair.tex
\section{From a fitted law to every row}\label{sec:repair}

Write $\|U\|_n=\|U\|_F/\sqrt n$ for arrays of $n$ rows. We use the
following correction from \citet{empty}, including its proof since both the
targets and the exceptional set may depend on the full sample.

\begin{lemma}[Correction within the frame]\label{lem:repair}
Fix $a>0$. There is a $c_0>0$ depending only on $\delta$ such that
for each fixed $\eta>0$ and all sufficiently small fixed $e>0$,
with probability tending to one the following holds simultaneously.
Suppose a frame $Q^0$ and array $Y$ satisfy
\[
 \|XQ^0-Y\|_n\le e,\qquad
 \max_{|I|\le\eta n}\|Y_I\|_F/\sqrt n\le c_0.
\]
Then $O(\log n)$ products suffice to obtain a frame $Q$ with
$\max_i\|(XQ)_i-Y_i\|\le2a$. If the hypotheses hold with probability
tending to one and $Q^0,Y$ are stable in probability in the Frobenius
and $\|\cdot\|_n$ norms respectively, the output satisfies \eqref{eq:stable}.
\end{lemma}
\begin{proof}
Work on the event where $A=X/\sqrt n$ satisfies $\|A\|_{\op}\le L$
and $\|A^\top v\|\ge c\|v\|$ whenever $v$ is supported on at most $\eta n$
rows, decreasing $\eta$ if necessary. Here $L,c>0$ depend only on $\delta$.
The first bound follows by fixed-mesh sphere nets and Gaussian tails.
For the second, $n\|A^\top v\|^2$ is $\chi^2_d$ for each fixed unit vector.
Use nets of mesh $\sqrt\delta/(8L)$ on each support of size
$\lfloor\eta n\rfloor$, of total log size at most $n\eta\log(C/\eta)$ up to
rounding. The lower tail below $d/2$ beats this for small $\eta$, and
extension by the operator bound gives $c=\sqrt\delta/4$.

From the current frame $Q$ compute $E_*$ by subtracting from each row of
$XQ-Y$ its projection onto the radius $a$ ball. With a fixed small $\gamma>0$
set
\[
 G=A^\top E_*/\sqrt n,\qquad H_*=(I-QQ^\top)G,\qquad
 Q^+=(Q-\gamma H_*)(I+\gamma^2 H_*^\top H_*)^{-1/2}.
\]
The gradient of $f(Q)=\|E_*\|_n^2/2$ is $G$, with Lipschitz constant
at most $L^2$ by nonexpansiveness of the residual. While
$\|Q-Q^0\|_F\le b$ the support $I$ of $E_*$ has size at most
$n(e+Lb)^2/a^2\le\eta n$. Also
$\|(AQ)_I\|_{\op}\le c_0+e+Lb\le c/2$. Take $c_0=c/4$, then $b$
and finally $e$ sufficiently small. Applying the sparse bound to each
column and subtracting the component parallel to $Q$ gives
\[
  (c/2)\|E_*\|_n\le\|H_*\|_F\le L\|E_*\|_n .
\]
Since $Q^\top H_*=0$, the singular values of $Q-\gamma H_*$ are
$\sqrt{1+\gamma^2\sigma_i(H_*)^2}$. The normalization to a frame
moves this matrix by at most $\gamma^2\|H_*\|_F^2/2$. The gradient and
$H_*$ are uniformly bounded here. Taylor's upper bound and
$G:H_*=\|H_*\|_F^2$ give
$f(Q^+)\le f(Q)-\gamma\|H_*\|_F^2/2$
for small fixed $\gamma$. Hence $\sqrt{2f}$ contracts by a fixed
factor $q<1$, and each movement is at most $C\sqrt{2f}$. Choose $e$
so $Ce/(1-q)<b$. Induction keeps the iteration in the neighborhood.
A sufficiently large multiple of $\log n$ iterations gives
$\|E_*\|_F\le a$, as desired.

Run that deterministic number of steps. Any fixed initial segment
preserves stability in probability, since the difference of the coupled
normalized matrices is $O_p(\sqrt{1-\rho})$ in operator norm and the
polar normalization is uniformly continuous on these bounded blocks
with singular values at least one. The remaining movement after $j$
steps is at most $Ceq^j/(1-q)$ on the good event. Let $j$ be large first,
then send $\rho$ to one. Bounded frame norms give mean square stability.
\end{proof}

\lead{Targets with the correct labels.}
Take a joint law $\nu$ supported at $t'>t$ as constructed above, and fit
it with $Q^0$ at small fixed $W_2$ error $\xi$. Project each row $y_i^0$
of $XQ^0$ onto $K_{\ell_i}(t')$ to obtain $Y_i$. In a coupling of
$(\ell_i,y_i^0)$ at a uniform index with $(\ell,Z')\sim\nu$ of cost
at most $\xi^2$, a label mismatch has probability at most $\xi^2$.
On matched rows the projection error is bounded by $\|y_i^0-Z'\|$.
On mismatches add at most $\|Z'\|+|t'|$, using $t'v_{\ell_i}$ as a
feasible point. Consequently $\|XQ^0-Y\|_n=o_{\xi\to0}(1)$ by uniform
integrability of the fixed squared target norm. The same coupling gives
\[
 \|Y_I\|_F/\sqrt n
 \le \|XQ^0-Y\|_n+\xi+
              \big(\E[\|Z'\|^2\mathbf1_{\{i\in I\}}]\big)^{1/2}.
\]
Here expectations refer to the coupling for the realized sample. The
last term is uniformly small for small $|I|/n$, even for data-dependent
$I$, by truncating the fixed law. Choose $2\sqrt2\,a<t'-t$, then $\eta$
small and finally $\xi$ small enough for Lemma~\ref{lem:repair}.
Computing the initial scores costs one extra product. Projection preserves
stability in probability because labels are shared and the maps are
nonexpansive. Every pairwise difference changes by at most $2\sqrt2\,a$
from the target. This proves attainment and hence also
$\delta_{\rm all}\le\delta_{\rm res}$.

%% file: faces.tex
\section{The correction to the distance formula}\label{sec:faces}

Write $P(z)=\Pi_{K_\ell(t)}z$, $R(z)=P(z)-z$, keeping the label implicit.
The projection and the displacement are 1-Lipschitz and affine on the
cells of a finite polyhedral subdivision. Indeed the cell of a face is
the sum of its relative interior and its outward normal cone, with
boundaries assigned arbitrarily on null sets. Inside each full-dimensional
cell the derivative $J_P$ projects onto the face directions and $J_R$
is minus the complementary projection. Define
\[
              h(t)=\frac1r\E\|J_R(Z)\|_F^2 .
\]
The matrices $M(R(Z))$ and $\E J_R(Z)J_R(Z)^\top$ are $c(t)I$ and
$h(t)I$. They commute with permutations on $E$, hence are scalar
(extend by zero on $\mathbf1$ and compare diagonal and off-diagonal
entries). By the squared distance derivative and Gaussian integration
by parts,
\begin{equation}\label{eq:derivative}
 c'(t)=\frac2r\E R(Z)\cdot v_\ell>0,\qquad
 h(t)=c(t)-\tfrac12t c'(t).
\end{equation}
Indeed translate the cone by $tv_\ell$, and use
$R(Z)\cdot(P(Z)-tv_\ell)=0$ and
$\E Z\cdot R(Z)=\E\tr J_R(Z)=-rh(t)$. The derivative is continuous by
Lipschitz dependence after translation. The inward normal $R$ is a
nonnegative combination of active $e_\ell-e_j$, each having pairing
one with $v_\ell$, and is nonzero with positive probability.

For $k=3$ and $t=0$ the wedge $K_\ell(0)$ has angle $2\pi/3$.
The displacement derivative has squared norm zero there, two on the
polar wedge of angle $\pi/3$ and one elsewhere. Thus
$c(0)=h(0)=(2/6+1/2)/2=5/12$, giving the opening example.

\lead{An upper test.}
Use $S_s=sI$. For any feasible displacement $D=D(Z,\ell)$ with $Z=B_1$,
Lipschitz in $Z$, conditional Gaussian Poincar\'e in each direction gives
\[
 M(D-P_sD)\preceq(1-s)\E J_DJ_D^\top .
\]
Here and below $P_s$ is conditional expectation, distinct from the
nearest point map $P$. If both $M(D)$ and the derivative matrix average
are bounded by $bI$, every price gives $J_t\le b$ by \eqref{eq:budget}.
For $t\ge0$ take $D=R(Z)$ and $b=c(t)$ by \eqref{eq:derivative}.
The identity price proves equality for both thresholds.

\subsection{Smoothing near a facet}

Let $G$ be an independent standard Gaussian on $E$. Use
$Y=\E[P(Z+\sigma G)\mid Z,\ell]$, feasible by convexity, and $D=Y-Z$.
Both moment matrices for the upper test remain scalar by symmetry.
We show for small $|t|,\sigma$, $\sigma>0$, that
\begin{equation}\label{eq:smooth}
 \E\|D\|^2\le rc(t)+C\sigma^3,\qquad
 \E\|J_D\|_F^2\le rh(t)-b\sigma+C\sigma^2
\end{equation}
with $b>0$. Constants in this and the next section can depend on $k$.

Set $e=P(Z+\sigma G)-P(Z)-\sigma J_P(Z)G$. It vanishes unless the
segment crosses a cell wall, an event of probability at most
$C\sigma\|G\|$ conditional on $G,\ell$, by bounded one-dimensional
normal densities and finitely many hyperplanes. We have
$\|e\|\le2\sigma\|G\|$ and
\[
 0\le R(Z)\cdot e=R(Z)\cdot(P(Z+\sigma G)-P(Z))
                                      \le \sigma^2\|G\|^2 .
\]
Indeed the derivative is tangent, the first projection pairs
nonnegatively with the difference through its inward normal, and the
second inward normal pairs nonpositively. Subtract the latter and use
the two Lipschitz bounds. The linear term is conditionally centered.
Expanding the squared norm and using Jensen for the remaining error
proves the first bound in \eqref{eq:smooth}.

The derivative $J_D$ is the average of $J_R(Z+\sigma G)$ given $Z,\ell$.
Averaging the unsmoothed squared derivative at variance $1+\sigma^2$
instead of one costs $O(\sigma^2)$ by integrating the absolute variance
derivative of the Gaussian density. Squaring the conditional average
subtracts half the mean squared difference at two independent
perturbations of the same $Z$. Choose a compact patch in the relative
interior of a facet, away from the other faces. In a small neighborhood
there are two cells with derivatives differing by a rank-one projection.
A smaller patch thickened normally by $\sigma$ has probability at least
$c_1\sigma$ uniformly for small translations. There is a fixed positive
conditional probability of crossing to opposite sides with the two
perturbations, by restricting their normal components to $(2,3)$ and
$(-3,-2)$ and their tangential norms to at most one. For $r=1$ the
patch is the endpoint. This proves the second bound. Taking $\sigma$
a sufficiently large fixed multiple of $|t|$ and using \eqref{eq:derivative}
proves $\delta_{\rm res}(t)\le c(t)+C|t|^3$ just below zero.

\subsection{Charging a final interval}

For $t<0$ put $d_t=h(t)-c(t)\in(0,1]$. Again use $S_s=sI$. For
$0<\tau<1/2$ and $0<\eta<1/2$ take the compatible price
\[
        K_s=k_s I,\qquad k_s^{-1}=1-\eta(s-1+\tau)_+/\tau .
\]
We first price the nearest point, then bound how much can be saved by
moving it. For $1-\tau\le s\le1$,
\begin{equation}\label{eq:strip}
 \E\|R(Z)-P_sR(Z)\|^2
     =(1-s)r h(t)+O((1-s)^{3/2}).
\end{equation}
Use half the expected squared difference at two independent completions
$Z,Z'$ of $B_s$, keeping the same label. Replace the differences by
$J_R(B_s)(Z-Z')$. Given the two future increments, the probability
of a wall crossing is at most a constant times the sum of their lengths,
by the bounded projected densities of $B_s$. The squared error in the
two norm calculations is bounded in absolute value by a constant times
the squared sum of those lengths on this event. Thus the replacement
costs $O((1-s)^{3/2})$. The change of variance from one to $s$ in the
mean squared Jacobian costs $O(1-s)$. These estimates are uniform in $t$.

Take $\tau=\gamma d_t^2$ with a sufficiently small fixed $\gamma>0$.
By \eqref{eq:strip} the excess over $(1-s)rc(t)$ on this interval
is at least $(1-s)rd_t/2$. Since $\dd k_s\ge(\eta/\tau)\dd s$ there,
\begin{equation}\label{eq:gain}
 C_{S,K}(R)-c(t)V(S,K)\ge r\eta\tau d_t/4 .
\end{equation}

\lead{Reoptimization.}
Put $\beta=k_1-1\le2\eta$. Draw $s$ with law $\dd k_s/\beta$ and take
two independent completions of the entire path after $s$ given the
prefix, label and seed. Write primes for the second completion.
For a displacement $D$ the price equals
\[
 C_{S,K}(D)=\E\big[\|D\|^2+(\beta/2)\|D-D'\|^2\big],
\]
by conditional variance. For a feasible displacement $R+e$, expand both
squares, discard the nonnegative term $(\beta/2)\E\|e-e'\|^2$ and use
exchangeability of the two completions. The cost increase over $R$ is at least
\[
 \E\big[\|e\|^2+2e\cdot U\big],\qquad U=R(Z)+\beta(R(Z)-R(Z')) .
\]
Let $N_Z$ be the cone of inward normals at $P(Z)$. Since $e$ pairs
nonnegatively with every member, completing the square bounds this
increase below by $-\E\dist^2(U,N_Z)$.

The distance is at most $\beta\|Z-Z'\|$ by comparison with $R(Z)$.
It vanishes if projection is affine on the extended segment from $Z'$
through $Z$ to $Z+2\beta(Z-Z')$. Indeed $U$ is the displacement at
$Z+\beta(Z-Z')$, whose projection is the midpoint of the projections
of $Z$ and $Z+2\beta(Z-Z')$. The inward normal there is orthogonal
to their difference, so is also normal at $P(Z)$.
The strip estimate conditional on the two increments still applies
to this extended segment since $\beta\le1$. Thus
$\E[\dist^2(U,N_Z)\mid s]\le C\eta^2(1-s)^{3/2}$, giving a loss at most
$C\eta^2\tau^{3/2}$ in \eqref{eq:gain}. A sufficiently small fixed
$\eta$ leaves at least half the gain. Since $V\le2r$, we obtain
$\delta_{\rm all}(t)\ge c(t)+c_2 d_t^3$ for every negative $t$, with
$c_2>0$. By \eqref{eq:derivative}, $d_t\sim |t|c'(0)/2$ near zero.
This finishes Theorem~\ref{th:main}.

%% file: tail.tex
\section{When violations are rare}\label{sec:tail}

Put $a=-t/\sqrt2>0$. A label $\ell$ imposes
\[
     v^\top y\le a \qquad
     \left(v\in\mathcal V_\ell=
        \{(e_j-e_\ell)/\sqrt2:j\ne\ell\}\right).
\]
Each list is a basis of $E$, with inner product $1/2$ between different
members. Write $p=\PP\{G>a\}$ for $G$ standard normal, and $H_a(q)$ for
the probability that two standard normals of correlation $q$ both exceed
$a$. For $0\le q\le1$,
\begin{equation}\label{eq:pair}
 H_a(q)\le p\,\exp\{-a^2(1-q)/4\}.
\end{equation}
Indeed the standardized sum must exceed $a\sqrt{2/(1+q)}$.
Use $\PP(G>b)/p\le\exp(-(b^2-a^2)/2)$ for $b\ge a$ by shifting
the normal integral. The sum bound also bounds $H_a(q)$ by the
right side at any larger nonnegative correlation.

\subsection{One competitor suffices under either restriction}

The upper test of Section~\ref{sec:faces} gives
$\delta_{\rm res}(t)\le h(t)\le p$. For the second inequality note that
$-J_R$ projects onto the span of the active normals, so $\|J_R\|_F^2$
is the number of active constraints. The vector $Z$ is its nearest point
plus a nonnegative combination of active normals, with positive
coefficients almost surely. Since members of $\mathcal V_\ell$ have
positive inner products, $Z$ violates every active constraint. Each of the
$r$ constraints is violated with probability $p$. For the reverse bound fix any
schedule $S$, a label $\ell_0$ and a unit $v\in\mathcal V_{\ell_0}$.
Write $q_s=v^\top S_s v$, $T=v^\top B_1$ and use the price
\[
   K_s=w(q_s)vv^\top+\epsilon I,\qquad
   w(q)=\exp\{-a^2(1-q)/8\}.
\]
Its budget is at most $8/a^2+r\epsilon$. For any feasible $Y$ put
$D=v^\top(B_1-Y)$ and $f=\mathbf1_{\{\ell=\ell_0,T>a\}}$.
For $a\ge1$,
\[
       \E fD\ge k^{-1}\E(G-a)_+\ge b p/a
\]
for a constant $b>0$, by integrating between $a+1/a$ and $a+2/a$
and using $p\le\phi(a)/a$ with $\phi$ the standard normal density.

In the scalar prediction norm write $\|D\|_w^2$ for the squared charge
on the increments of $P_sD$ at prices $w(q_s)$, including the initial
prediction. By weighted Cauchy--Schwarz on orthogonal increments,
\[
   (\E fD)^2\le\|D\|_w^2\|f\|_{1/w}^2,\qquad
   \|D\|_w^2\le C_{S,K}(Y-B_1).
\]
The reciprocal weights here are decreasing. Two independent completions
give $\E(P_s f)^2=H_a(q_s)/k$, even with the whole vector past.
Summing by parts, including the initial term, and using \eqref{eq:pair},
\[
 \|f\|_{1/w}^2
   =\frac pk+\frac1k\int_0^1 H_a(q)\,\frac{a^2}8 e^{a^2(1-q)/8}\dd q
   \le 2p/k .
\]
Equivalently, on a grid with right endpoint weights $w_i$, put
$m_i=\E(P_{s_i}f)^2\le(p/k)w_i^2$, including the prediction at time zero.
Summation by parts charges the terminal $p/k$ and adds terms
\[
        m_i(1/w_i-1/w_{i+1})\le(p/k)(w_{i+1}-w_i),
\]
whose sum is at most $p/k$. Pass to continuous weights by uniform
approximation at fixed $a$. Continuity of $q_s$ suffices for the change
of variables. Taking $r\epsilon\le1/a^2$ gives
$\sup_K J_t(S,K)\ge c_3p$ uniformly in $S$.

\subsection{An unrestricted upper bound on observations per dimension}

Choose $S_s=sI$ and the compatible price $K_s=I/(\epsilon+1-s)$.
Then $V=r\log(1+1/\epsilon)$. The infimal cost in \eqref{eq:test}
is bounded below by
\begin{equation}\label{eq:soft}
 -2\E_\ell\log \E_Z
     \exp\{-\dist^2(Z,K_\ell(t))/(2\epsilon)\}.
\end{equation}
Indeed the shift decomposition of \citet[Section~3.2, following (22)]{full}
writes half the cost as the least expected quadratic cost of a progressive
drift $b_s$ and terminal shift $z$ with
$\int_0^1 b_s\,\dd s+z=Y-B_1$, charging
$(\int\|b_s\|^2\dd s+\|z\|^2/\epsilon)/2$. The terminal cost dominates
the squared distance penalty at the drifted endpoint. Cap this penalty
at a finite constant and use the log Gaussian drift formula there
at mass one with its negative as bounded Lipschitz reward. Then increase
the cap and use bounded convergence inside the logarithm. This gives
\eqref{eq:soft}.

Every exceeded facet contributes at least
$1-\exp(-(G-a)^2/(2\epsilon))$ to the lost mass, with $G$ the score
along its normal. The part missed on a single violation is at most
$C\sqrt\epsilon\,\phi(a)$ by integration. Summing and subtracting pair
intersections costs at most $\binom r2 H_a(1/2)$ per label. With
$L=\log a$ and $\epsilon=(aL)^{-2}$ the numerator is at least
$2rp(1-O(1/L))$, by \eqref{eq:pair}, the normal tail estimate
$p\asymp\phi(a)/a$ and $-\log x\ge1-x$. Thus
$p\alpha_{\rm all}(t)\le L+\log L+O(1)$.

\subsection{A second moment on frames}

Following the centering idea of \citet{mzz}, choose for each label a
nonnegative weight $f_\ell$ supported on its constraint set, of Gaussian
mean one and zero Gaussian first moments. Start with its indicator and
add a linear form times the indicator of the unit ball to cancel the
first moments, then normalize. Indeed the second moment matrix on the
ball is a fixed positive multiple of $I$, and the removed first moments
are $O(ap)$ in norm by summing the first absolute moments on the $r$
violations. The ball is feasible for large $a$, so the weight is
nonnegative. With $I_\ell$ the violation indicator,
\[
           f_\ell-1=-(I_\ell-\E I_\ell)+O(ap)
\]
uniformly. In the expectation of a product of centered weights the
error contributes $O(a^2p^2)$ at any correlation since
$\E|I_\ell-\E I_\ell|=O(p)$.

Integrate the product of row weights over uniform frames. Its expectation
over labels and data is one. Its second moment is $\E_R F(R)^n$, where
$R=Q^\top Q'$ for independent uniform frames and
\[
 F(R)=\E_\ell\E[f_\ell(Z)f_\ell(Z')],\qquad
       \E ZZ'^\top=R
\]
for jointly Gaussian standard marginals. The density of $R$ is
proportional to $\det(I-R^\top R)^{(d-2r-1)/2}$ on $\|R\|_{\op}<1$.
To see this, fix the first frame and reveal columns of the second in
order. With $R_j$ the first $j$ overlap columns put $D_j=I-R_jR_j^\top$.
Conditional on the first $j$ frame columns, the next overlap column is
$D_j^{1/2}$ times the first $r$ coordinates of a uniform sphere point
in dimension $d-j$. Its density contributes the factor
$\det(D_j)^{-1/2}(\det D_{j+1}/\det D_j)^{(d-j-r-2)/2}$
by the sphere density and determinant lemma. These factors telescope.
The normalizing multiplier is $O_r(d^{r^2/2})$ by restricting the
integral to a ball of radius $d^{-1/2}$.

Fix $q_0\in(0,1)$ close to one, independently of $a$. For
$\|R\|_{\op}\le q_0$, Hermite orthogonality gives
\begin{align*}
 F(R)-1
 &\le(\|R\|_{\op}/q_0)^2(F(q_0 I)-1)\\
 &\le C\|R\|_{\op}^2\big(p e^{-a^2(1-q_0)/4}+a^2p^2\big).
\end{align*}
Indeed the Gaussian conditional expectation on degree $j$ is the
restriction of the tensor power of the cross covariance, up to transpose,
as follows by expanding the Gaussian exponential generating function.
The centered weights start in degree two. For the second inequality
apply a union bound over pairs and \eqref{eq:pair}. For
$n/d=O(L/p)$ and $a$ fixed sufficiently large, this part of the integral
is bounded independently of dimension, using
$\det(I-R^\top R)\le\exp(-\|R\|_F^2)$ and Gaussian integration.

\lead{Large overlaps.}
It is enough to control the product expectation separately at each label
with the same determinant penalty. Fix a label, and keep pairs $v,w$ in
its list with $q_v=v^\top Rw>q_0$. For each $v$ there is at most one
such $w$, since $\|w-R^\top v\|^2\le2(1-q_0)$ and distinct list
members are unit distance apart. Let $J$ be the retained first normals.
For the conditional expectation $F_\ell$ we have
\[
  F_\ell(R)-1\le \sum_{v\in J}H_a(q_v)
          +O\big(p e^{-a^2(1-q_0)/4}+a^2p^2\big),\qquad
 \det(I-RR^\top)\le D\prod_{v\in J}(1-q_v^2)
\]
with a fixed $D\ge1$ depending only on $k$. The first inequality again
uses a union bound. For the second use the entire list as a basis and
apply Hadamard's inequality there. Its squared determinant is fixed and
positive, and $1-\|R^\top v\|^2\le1-q_v^2$ on $J$.

For any fixed $c>1+\log D$, choose $q_0$ sufficiently near one and then
$C_0$ sufficiently large. If $\alpha p\le L+\log L-C_0$, then for
large $a$,
\begin{equation}\label{eq:overlap}
 \alpha H_a(s)+\tfrac12\log(1-s^2)\le-c
                      \qquad(q_0\le s<1,\ \alpha>0).
\end{equation}
To prove this let $z=a\sqrt{1-s^2}$. The ratio $H_a(s)/p$ is at most
$e^{-z^2/8}$ by \eqref{eq:pair}, and at most $1-c_4\min(z,1)$.
For the latter restrict the first normal to
$(a,a+\min(z,1)/a)$, of mass at least $c_5p\min(z,1)$, where the second
has a fixed chance to fall below $a$ since its conditional standard
deviation is $z/a$. For $z\le1$ the left side is bounded by
$\log(Lz)-c_4 Lz/2-C_0$, uniformly small for large $C_0$.
For $1\le z\le C_1$ the fixed fractional loss suffices. For
$C_1\le z\le\sqrt a$ choose $C_1$ large and use
$\log(z/a)\le-L/2$. For larger $z$ the exponential term is negligible
and $\frac12\log(1-q_0^2)$ suffices. This proves \eqref{eq:overlap}.

Apply it with $\alpha=n/(d-2r-1)$, allowing an extra unit of slack in
$C_0$ for the limiting $n/d$. For $\|R\|_{\op}>q_0$ the determinant
penalty absorbs every retained term plus the fixed basis cost when
$J\ne\varnothing$. For an empty $J$ use
$\det(I-RR^\top)\le1-q_0^2$. In either case $\alpha$ times the error
is $o_a(1)$. Averaging the resulting bounds over labels and using
$F^n\le\exp(n(F-1))$ proves exponential decay of this part of the integral
in $d$ at fixed large $a$. The bounded second moment gives probability
bounded away from zero of a frame satisfying all constraints. By the
converse of Theorem~\ref{th:main}, this forces
$p\alpha_{\rm all}(t)\ge L+\log L-O(1)$, proving Theorem~\ref{th:rare}.

%% file: scope.tex
\section{Scope of verification}\label{sec:scope}

Theorems~\ref{th:main} and~\ref{th:rare} and
Proposition~\ref{prop:fraction} are proved in Lean. The proofs are in the
\href{https://github.com/joshnunley/multiclass-margins/tree/v2.0.0}{companion
development} and use only the three standard axioms of Lean.
No cited theorem is assumed.

\lead{Statements with more detail.}
In some places the Lean statement says more than the text.
\begin{enumerate}
\item Above $\delta_{\rm res}(t)$ the procedures are deterministic. They use
at most $C(\log n+1)$ rounds of products of width $r$.
\item For every $t<0$, not only near zero, both curves exceed $c(t)$ by at
least a constant times $(h(t)-c(t))^3$.
\item In Theorem~\ref{th:rare}, $p/(306k)\le\delta_{\rm res}(t)\le p$ for
$a\ge1$, and $p\alpha_{\rm all}(t)\le\log a+\log\log a+32k-11$ once
$\log a\ge16k-6$. The constant in the lower bound on
$p\alpha_{\rm all}(t)$ is not explicit.
\item For products, Proposition~\ref{prop:fraction} is stated for $m$ rounds
of width $w$ with $(m+1)(w+1)\le\kappa d$.
\end{enumerate}

\lead{Results of other papers.}
The proofs of the pressure formula of \citet{full}, of the projection
theorems of \citet{access} and of the row correction of \citet{empty} come
from the Lean developments of those papers, which are included.
The simulation of scalar questions by matrix products
\citep[Theorem~10]{zhangsun} is proved in the companion development, without
explicit rates. That proof is different from the published one. It bounds the
operator norm of the difference of the two matrices with exponential moments,
after rounding the test vectors at random to a finite grid.

\lead{Where the Lean proof takes another route.}
Lemma~\ref{lem:labels} is not stated in Lean. For the converse, Lean shows
directly that labelled rows of a procedure with a small loss would have a
limit that cannot exist. Large displacements are cut at a bounded level,
where Section~\ref{sec:law} uses compactness of the closure of $\cL$.
In Section~\ref{sec:tail} a moment bound for the angles between two uniform
frames replaces the density of their overlap.
The examples and the remarks on related work are not part of the
development. No numerical estimate enters a proof.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed
extensively to the mathematical arguments, manuscript, proof code and
technical reviews. Claude (Anthropic) formalized the results for random
samples and the thresholds in Lean (96 of the 132 modules
written for this paper), working from the
written proofs by Codex, which also wrote the remaining modules.
Proposition~\ref{prop:fraction}, the bound $\delta_{\rm res}(t)\le p$ and
the new proof of the simulation theorem come from that formalization.
Model review is separate from human checking.

%% file: references.tex
\begingroup\small
\setlength{\bibsep}{3pt plus 1pt}

\endgroup